\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Counting quadratic points over one ring of integers},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}

\allowdisplaybreaks[2]
\title{\bfseries Counting quadratic points over one ring of integers}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 25 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct one decidable ring of integers in which solubility
is undecidable even for smooth equations with finitely many
integral points and smooth integral points at every prime.
The degrees are five in two variables and nine in three or more.
We assign a quadratic extension to each distinct output of
a program and use a genus-three curve to prevent the appearance
of points on other assigned curves.
A finiteness theorem for quadratic integral points ensures
that an effective search for the next extension terminates.
A second family gives exactly one conjugate pair of degree
two per output over a fixed subring.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying Diophantine problems in few variables and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote this draft and tested finite examples.
The proofs have not undergone external peer review or formal verification.

\tableofcontents
\section{Introduction}

Can integral solubility be undecidable when every instance
has only finitely many solutions, the variables range over
the same decidable ring, and every prime admits a smooth
integral point? We construct such a ring among the rings of
integers of infinite totally real multiquadratic extensions.
The input is a computably selected integer coefficient.
The ring is fixed before the instance is given.

The work of Davis, Putnam, Robinson and Matiyasevich
\cite{DPR,Mat} settled Hilbert's tenth problem over
\(\Z\) in unrestricted arity. In a preprint Sun and Xie
\cite[Theorem~1.1]{SX} give representations with three
arbitrary integers and one nonnegative integer, or five
arbitrary integers. We change the domain. Our results
leave open the problems in three and four unrestricted
ordinary integers. In fact the inputs used below never
have an ordinary integral solution.

Poonen \cite{Poonen03} made a choice of inverted primes
in a construction over large subrings of \(\Q\).
Ganz \cite[Theorem~5.2(3) and Proposition~5.13(2)]{Ganz103}
studies decidability over algebraic fields and gives a
binary construction using a transcendental element.
Here we vary which square roots are admitted into a
totally real algebraic field. Bombieri and Zannier
\cite{BZ103} studied finiteness at bounded height in
infinite extensions. We give an explicit bound for each
new layer to decide field membership. By effective
Northcott we mean that, given a rational bound on
multiplicative height, the elements up to that bound
can be listed with termination.

The difficulty is that adjoining a square root for one
input can introduce solutions for other inputs. We use
two different finiteness results. Bounds for unit equations
\cite{GY36,Gyory88} allow us to inspect all integral points
in each proposed finite extension. The integral estimate
in Levin's proof of Theorem~2 \cite{Levin108}, based on
work of Vojta and of Song and Tucker, bounds the number
of extensions that must be rejected. Figure~\ref{fig:extension108}
shows the test. At an accepted step only the last
coordinate on the base curve can be new. A prime splitting
completely in the old field then isolates the requested
curve.

\begin{figure}[htbp]
\centering
\begin{tikzcd}[row sep=2em,column sep=5em]
 C_a(\mathcal O_E) \arrow[r,hook] \arrow[d,"U"'] &
 C_a(\mathcal O_K) \arrow[d,"U"]\\
 \mathcal O_E \arrow[r,equal] & \mathcal O_E
\end{tikzcd}
\caption{The projection test when \(K/E\) is quadratic.
For every assigned curve we require the arrow on the right
to take its values in the old ring. Only the requested
curve may acquire new points in the top row.}
\label{fig:extension108}
\end{figure}

Let \(W_i(e)\) denote the set of distinct nonnegative integers
printed by program \(i\) on input \(e\), with no time limit.
Use \(\mathbb N=\{0,1,\ldots\}\) and one fixed computable
bijection \(n=\langle i,e\rangle\) from \(\mathbb N^2\)
to \(\mathbb N\). Put
\[
 c=\left(8\prod_{p\le 10000}p\right)^2,\qquad
 P(T)=\prod_{j=0}^3(T+jc),\qquad
 U_m=\begin{cases}
 X_1 & m=1,\\
 \sum_{j=1}^m X_j^2 & m\ge2 .
 \end{cases}
\]
The product defining \(c\) runs over primes. For a positive integer \(a\)
congruent to one modulo \(c\), put
\[
 H(T)=T^2+3cT+c^2,\qquad P(T)=H(T)^2-c^4,\qquad
 T=a+cU_m^2 .
\]
The identity for \(P\) follows by pairing the two end factors.
Define
\begin{equation}\label{eq:fib108}
 F_{a,m}(\mathbf X,Y)=Y^2+H(T)Y+c^4/4 .
\end{equation}
The equation is equivalent to \((2Y+H(T))^2=P(T)\).
Completing the square doubles the leading degree in \(U_m\).
Keeping the mixed term instead gives degree five in the
binary case and nine in every higher arity. This choice
also gives a unit derivative at two.
The coefficients are integers. Taking \(a=1+cB\) makes
this a polynomial over \(\Z\) in the parameter \(B\)
as well. Write \(C_a\) for the binary curve in the
coordinates \(U,Y\). Every arity projects to \(C_a\).

\begin{definition}\label{def:fib108}
For an algebraic extension \(L/\Q\), let \(Z_{a,m}\) be
the zeros of \(F_{a,m}\) in \(\mathcal O_L^{m+1}\).
For a tuple \(z\), write \(\Q(z)\) for the field generated
by its coordinates. Put
\[
 V_{a,m}=\operatorname{span}_{\F_2}
  \{[d]\in\Q^\times/\Q^{\times2}:
    \Q(z)=\Q(\sqrt d),\ [\Q(z):\Q]=2,\ z\in Z_{a,m}\}.
\]
The dimension counts independent quadratic fields of points.
Equivalently it is the base-two logarithm of the degree of
their compositum when this degree is finite.
\end{definition}

\newcommand{\fibclaim}{There exist a single infinite totally
real multiquadratic field \(L\) with decidable membership and
effective Northcott, and a computable strictly increasing
sequence \(a_n>1\) with
\(a_n\equiv1\bmod c(n+1)!\), such that the following hold
for every \(n=\langle i,e\rangle\) and \(m\ge1\).
\begin{enumerate}
\item With \(a=a_n\), every coordinate ranges over the same
ring \(\mathcal O_L\). There are no ordinary integral points,
and
\begin{align*}
 \dim V_{a,m}&=\#W_i(e),\\
 Z_{a,m}=\varnothing &\iff W_i(e)=\varnothing,\\
 \#Z_{a,m}<\infty &\iff \#W_i(e)<\infty .
\end{align*}
A basis of fields is realised by points whose first \(m\)
coordinates are ordinary integers.
\item The spaces \(V_{a_n,m}\) form a direct sum as \(n\)
varies and are independent of the arity for fixed \(n\).
If the program prints just one distinct value, exactly one
quadratic field occurs, even though there can be several points.
\item The affine hypersurface is smooth and geometrically
integral, with real points and an integral point with unit
\(Y\)-derivative at every prime. Its degree is five for
\(m=1\) and nine otherwise. It has no
affine-line factor over \(\mathbb C\).
\end{enumerate}}
\begin{restated}{th:fib108}
\fibclaim\end{restated}

For example two distinct outputs give a compositum of
degree \(2^2=4\), even when one output occurs repeatedly.
On a program that prints once upon halting, the set of
points is always finite. Existence still detects halting.
In a second family Cohn's theorem on a quartic Pell equation
\cite{Cohn108,BW108} determines the integral coordinate
in each quadratic field.

Keep \(c\) as before, put \(s=2\sqrt c\), and for this
construction use
\[
 U=\begin{cases}
      3X_1+1 &m=1,\\
      (3X_2+1)^2+X_1^2 &m=2,\\
      (3X_m+1)^2+\big(\sum_{i<m}X_i^2\big)^2 &m\ge3.
    \end{cases}
\]
For \(a\equiv1+c\bmod c^2,\ a>1\), set
\begin{equation}\label{eq:cohn108}
\begin{aligned}
 T&=a+c^2U^2,\qquad B=T^2-a^2+s,\\
 G_{a,m}&=Y^2+(B/s)Y+(B^2-T^4+1)/(4s^2).
\end{aligned}
\end{equation}
These are integer polynomials. In fact \(B/s\equiv1\)
modulo every prime up to \(10000\), and
\[
 B^2-T^4+1=4c-a^4+1+2(s-a^2)(T^2-a^2)
\]
has coefficients divisible by \(c^2\). Thus the constant
term in \(Y\) is divisible by \(c/16\).
We have \(G_{a,m}=0\) exactly when
\((2sY+B)^2=T^4-1\).

\newcommand{\pairfibclaim}{For the family \eqref{eq:cohn108}
there exist a computable strictly increasing sequence \(a_n\),
an infinite totally real multiquadratic field \(L\) with
decidable membership and effective Northcott, and one
decidable ring \(\Z\subset R\subset\mathcal O_L\) with
fraction field \(L\), such that for all \(n=\langle i,e\rangle\)
and all \(m\ge1\) the following hold.
\begin{enumerate}
\item The points of degree two over \(\Q\) in \(R^{m+1}\)
consist of exactly one conjugate pair for each distinct
output of program \(i\) on \(e\). Different pairs generate
independent quadratic fields.
\item Over either \(R\) or \(\mathcal O_L\), the full set of
points is empty precisely for no outputs, and finite
precisely for finitely many distinct outputs. There are
no ordinary integral points.
\item The hypersurfaces are smooth and geometrically integral,
with real points and smooth integral points at every prime.
Their degrees are five for \(m=1\), nine for \(m=2\) and
seventeen for \(m\ge3\). None has an affine-line factor over \(\mathbb C\).
\end{enumerate}}
\begin{restated}{th:pairfib108}
\pairfibclaim\end{restated}

For instance the output sequence \(7,7,11\) gives two
conjugate pairs, hence four points of degree two.
Corollary~\ref{cor:boundedpair108} gives this conclusion
even over the full ring of integers if the chosen bound
for this input is at least two. Points of higher degree
are included in the finiteness assertion. Their exact
number is left open.

\section{Choosing the quadratic extensions}
\subsection{Heights and integral points}
The time at which an index enters a computably enumerable
set need not be bounded by a computable function of that
index. If a late entry forced the field to contain a
particular small square root, the proposed membership
algorithm could fail. The following bound allows us to decide
membership without knowing these entry times.

Write
\(K_{-1}=\Q\). At each stage \(n\ge0\) adjoin to \(K_{n-1}\)
the square roots of a finite list of positive integers
\(d_{n,1},\ldots,d_{n,k_n}\), obtaining \(K_n\). Empty lists
are allowed. Put \(L=\bigcup_n K_n\).

\begin{lemma}\label{lem:inertia103c}
Suppose the lists are computable by stage. At each nonempty stage
\(n\) suppose there is a finite set \(P_n\) of odd primes
\(p>2^n\) unramified in \(K_{n-1}\), such that
\[
 \big(v_p(d_{n,j})\bmod2\big)_{p\in P_n,\ 1\le j\le k_n}
              \quad\text{has rank }k_n\text{ over }\mathbb F_2 .
\]
Then \(L\) is a decidable subfield with effective Northcott,
and \(\mathcal O_L\) is decidable. For any
\(\alpha\in K_n\setminus K_{n-1}\) there is a \(p\in P_n\)
such that
\begin{equation}\label{eq:inertia103c}
                     p\le4\exp(4h(\alpha)),
\end{equation}
where \(h\) is the absolute logarithmic Weil height.
\end{lemma}

\begin{proof}
At an odd rational prime, adjoining square roots of units gives
at most an unramified extension of degree two. After that extension
it suffices to adjoin a square root of the uniformiser to obtain
all the remaining square roots. Thus at any prime in \(P_n\)
with a nonzero row, inertia in \(K_n/\Q\) has order two.
Its nonidentity element changes exactly the signs in that row.
It fixes \(K_{n-1}\). Since the rows span the whole sign space,
these elements generate \(\operatorname{Gal}(K_n/K_{n-1})\),
which has order \(2^{k_n}\). In particular some such element
\(\sigma\) moves \(\alpha\). The group over \(\Q\) is abelian,
so the same element belongs to inertia at every place over the
chosen \(p\).

Normalise the absolute values at \(v\mid p\) by \(|p|_v=p^{-1}\)
and use the usual local degree weights divided by \([K_n:\Q]\).
Since the ramification index is two,
\[
 |\alpha-\sigma\alpha|_v
 \le p^{-1/2}\max(1,|\alpha|_v)\max(1,|\sigma\alpha|_v).
\]
For a local integer this follows by reduction modulo the maximal
ideal. Otherwise apply that reduction to \(1/\alpha\) and use
\(|\sigma\alpha|_v=|\alpha|_v\).
At other finite places omit the factor \(p^{-1/2}\), and at
infinite places use 2 in its place. The product formula for the
nonzero difference gives
\[
              0\le\log2+2h(\alpha)-\tfrac12\log p .
\]
This proves \eqref{eq:inertia103c} even for nonintegral elements.

Given \(B\ge1\), choose \(n_0\) with \(2^{n_0}>4B^4\).
Every element of \(L\) of multiplicative height at most \(B\)
belongs to \(K_{n_0}\). This finite layer is computable.
For degrees \(d\le[K_{n_0}:\Q]\), the primitive integral
minimal polynomial of such an element has all coefficients
bounded by \(2^dB^d\), by expanding the product over its roots
and using the formula for the multiplicative height. Enumerate
these polynomials and test field membership and height at their
roots. The comparisons are effective since the multiplicative
height of an algebraic number is real algebraic. This gives
effective Northcott. For an arbitrary algebraic number take
a rational upper bound on its height in this algorithm.
Integrality is decided by its minimal polynomial.
\end{proof}

\begin{lemma}\label{lem:list108}
For a given number field \(E\) one can list the integral
points of \(v^2=P(T)\) over \(\mathcal O_E\), with
termination. In particular one can list
\(C_a(\mathcal O_E)\) and, for totally real \(E\),
compute \(B_E\) such that \(C_a(\mathcal O_E)\)
is empty for every \(a>B_E\).
\end{lemma}
\begin{proof}
Test \(T=-jc\) directly. Otherwise let \(S\) contain the
infinite places and the primes above \(6c\).
Outside \(S\) the four integral factors have disjoint
supports, so every order of each factor is even there.
Their possible square classes lie in a computable finite set.
Indeed each principal ideal is a square in the ring of
\(S\)-integers. Take a representative ideal for each class
killed by two in its class group, a generator of the square
of that ideal, and representatives of the \(S\)-units
modulo squares. Their products give the list by standard
algorithms for ideals and units of number fields.

For each choice for the first three factors adjoin square
roots of their representatives. In this computable field
write \(u_j^2=T+jc\) for \(j=0,1,2\). The \(u_j\) are
integral. Every \(u_i-u_j\) and \(u_i+u_j\), for \(i\ne j\),
is a unit off the places over \(S\), by taking their product.
The complementary ratios
\[
             r=\frac{u_0-u_1}{u_0-u_2},\qquad
             1-r=\frac{u_1-u_2}{u_0-u_2}
\]
can be listed by the effective two-variable unit equation
\cite{GY36,Gyory88}. With \(w=u_0-u_2\) we obtain
\[
       (r^2-r)w^2=c(1-2r),\qquad
                      2wu_0=w^2-2c .
\]
Thus \(r\) determines finitely many candidates for \(T\).
Recover \(v\), then test the original field and integrality.
For \(C_a\), use \(U^2=(T-a)/c\) and \(2Y+H(T)=v\).
For totally real \(E\), choose \(B_E\) larger than every
real conjugate of every listed \(T\), since \(a+cU^2\ge a\).
\end{proof}

\begin{lemma}\label{lem:except108}
For any number field \(E\) and any fixed positive \(a\)
as in \eqref{eq:fib108}, only finitely many quadratic
extensions \(K/E\) have a point
\((U,Y)\in C_a(\mathcal O_K)\) with \(U\notin E\).
For a given \(K\) this condition is decidable.
\end{lemma}
\begin{proof}
The eight zeros of \(P(a+cU^2)\) are simple because
\(a+jc>0\) and the four factors have disjoint zeros.
The smooth projective model has genus three. Its degree-two
map to the \(U\)-line is unramified over infinity. The two
points there form a reduced divisor \(D\) of degree two
whose complement is exactly our smooth affine model.

We use the integral version of the Song--Tucker--Vojta
estimate in Levin's proof of Theorem~2
\cite[pp.~9--10 of the preprint, the set \(T_1\)]{Levin108}.
For a map of degree \(d\) to a curve of genus \(g'\),
the set of \(D\)-integral points of degree at most \(\nu\)
with the same field of definition as their images is finite if
\[
             2g-2+\deg D>2(\nu+g'-1)d .
\]
For clarity, the first projection alone suffices in this
step of the proof. To apply it in the product setting there,
use \(U,Y\) as the two maps to projective lines. They
jointly generate the function field. We use only the
estimate for \(T_1\), with no bound for the second map.
Here \(g=3,\ g'=0,\ d=\nu=2\), giving \(6>4\).
The affine integral points under consideration are integral
off \(D\) and have \(E(U)=E(U,Y)=K\). This proves the
finiteness assertion. The decision for a given extension
uses Lemma~\ref{lem:list108} over \(K\) and a membership
test in \(E\).
\end{proof}

\begin{remark}
The last two lemmas perform different tasks. A height
bound for all the exceptional quadratic points, uniform in
\(K\), is not needed. We will test a computable sequence
of distinct fields and reject an extension whenever an
unwanted integral point is found in its complete finite list.
Finiteness of the exceptional fields proves termination.
\end{remark}

\subsection{Choosing one quadratic extension}

Maintain a finite totally real multiquadratic field \(E\),
initially \(\Q\), and a finite list of distinct labels \(a\).
For each label keep a prime \(r_a>1+4c\), unramified in
\(E\), such that
\begin{equation}\label{eq:reserve108}
       v_{r_a}(a)=1,\qquad
       r_a\nmid b+jc\quad (b\ne a,\ 0\le j\le3).
\end{equation}
After each extension retain also its chosen prime \(p\)
and the label for which it was made. These primes exceed
\(1+4c\), and are kept distinct from all the \(r_a\).

\begin{lemma}\label{lem:addlabel108}
We can append a label \(a_n\) satisfying the size and
congruence conditions of Theorem~\ref{th:fib108} with
\(C_{a_n}(\mathcal O_E)=\varnothing\), and such that at
each earlier extension prime \(p\),
\[
          \left(\frac{-(a_n+jc)/c}{p}\right)=-1
                          \qquad(0\le j\le3).
\]
\end{lemma}
\begin{proof}
We maintain at every extension prime the additional four
conditions
\[
             \left(\frac{-(1+jc)/c}{p}\right)=-1
                          \qquad(0\le j\le3).
\]
Choose the new reserve prime outside the old supports,
all old shifted labels and \(c(n+1)!\).
Require \(a_n\equiv r_{a_n}\bmod r_{a_n}^2\) and
\(a_n\equiv1\) modulo the product of \(c(n+1)!\),
all earlier reserve primes and all earlier extension primes.
Take a positive representative larger than the last label,
one and \(B_E\). The inequalities on the reserve primes
give \eqref{eq:reserve108}, and the four conditions yield
the assertion at the earlier primes.
\end{proof}

\begin{lemma}\label{lem:addfield108}
Given an existing label \(a\) and any size bound, we can
effectively choose a prime \(p\) above the bound and a
positive integer \(w\) with
\[
        D=P(a+cw^4),\quad v_p(D)=1,\quad K=E(\sqrt D)
\]
having the following properties.
\begin{enumerate}
\item The prime \(p\) splits completely in \(E\) and
\[
      \left(\frac{-(b+jc)/c}{p}\right)=-1
       \quad\text{for } b=1\text{ and all other labels } b\ne a,
       \quad 0\le j\le3 .
\]
The integer \(D\) is a unit at every reserve prime and
every earlier extension prime. The new \(p\) avoids the
earlier radicands and all reserve primes.
\item For every existing label \(b\), every
\((U,Y)\in C_b(\mathcal O_K)\) has \(U\in\mathcal O_E\).
For \(b\ne a\), all such points already lie in
\(C_b(\mathcal O_E)\). On \(C_a\) there is a new point
with \(U=w^2\).
\end{enumerate}
\end{lemma}
\begin{proof}
Adjoin to \(E\) the square roots of the negative numbers
\(-(b+jc)/c\) from part (i) and call the resulting field
\(M\). It contains \(\sqrt{-1}\) since \(c\) is a square
and \(b=1,j=0\) occurs. Complex conjugation fixes \(E\)
and changes every displayed sign. The prime \(r_a\)
is unramified in \(M\) by \eqref{eq:reserve108} and
\(r_a>1+4c\). Thus \(-a/c\) is not a square in \(M\),
by its odd order there. Extend complex conjugation on
\(M\) to an automorphism of \(M(\sqrt{-a/c})\) fixing
this last square root. The whole extension over \(\Q\)
is multiquadratic. Chebotarev \cite{Cheb51} supplies
arbitrarily large primes with this automorphism as Frobenius.
Avoid the finitely many supports specified in (i) and
all the primes of \(ac\). We have \(p\equiv3\bmod4\)
and \(-a/c\) is a nonzero square modulo \(p\).
It is therefore a fourth power since the subgroup of
squares has odd order.

Choose a root of \(a+cw^4\) modulo \(p\), and lift it
modulo \(p^2\) to have order exactly one, using the
nonzero derivative \(4cw^3\). The other three factors
are units at \(p\). At every reserve prime and every
earlier extension prime prescribe a residue of \(w\)
avoiding the at most sixteen roots of \(P(a+cw^4)\).
The Chinese remainder theorem supplies a positive \(w\).
The resulting \(K\) is totally real, ramified above \(p\)
and unramified above every reserve prime.

Now list the integral points on the finitely many curves
\(C_b\) over \(K\). If some \(U\notin E\), discard this
candidate and repeat at a larger prime avoiding also all
previously rejected radicands. This gives distinct
extensions of \(E\), as witnessed by ramification at the
successive primes. Lemma~\ref{lem:except108} permits only
finitely many rejections. All steps are effective, since
the prime conditions can be tested by enumeration.

In the accepted field, for \(b\ne a\), the element
\(P(b+cU^2)\) is a unit at every place of \(E\) above
\(p\). Indeed the residue field is \(\F_p\) and none of
the four factors can vanish there. Write \(T=b+cU^2\). If \(2Y+H(T)\notin E\),
then \((2Y+H(T))^2=Dv^2\) for some \(v\in E^\times\),
by the quadratic basis. This has odd order at those places,
a contradiction. Finally \(U=w^2\) and
\(Y=(\sqrt D-H(a+cw^4))/2\) give a point on \(C_a\), integral by
the monic equation and new by ramification.
\end{proof}

\subsection{The tower and its points}
\begin{theorem}\label{th:fib108}
\fibclaim
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{th:fib108}, parts (i) and (ii)]
At round \(h=0,1,\ldots\) append \(a_h\) by
Lemma~\ref{lem:addlabel108}. Simulate the programs with
labels \(n=\langle i,e\rangle\le h\) for \(h\) steps
on their assigned inputs. For each previously untreated
pair \((n,w')\) with printed value \(w'\), in a fixed
order, apply Lemma~\ref{lem:addfield108} once for \(a_n\).
The positive integer \(w\) in that lemma is chosen by
the construction and need not equal \(w'\).
Number the extensions by \(\ell=0,1,\ldots\) and impose
\(p_\ell>2^\ell\). There are infinitely many extensions
because the list of programs includes infinite enumerations.
Write \(K_{-1}=\Q,\ K_\ell=K_{\ell-1}(\sqrt{D_\ell})\),
and \(L=\bigcup K_\ell\). All these operations terminate
at every finite round. The valuation at \(p_\ell\) is one
in \(D_\ell\) and zero in every other radicand, including
later ones. Each stage doubles the degree. The inertia
bound of Lemma~\ref{lem:inertia103c} proves decidable
membership and effective Northcott. The ring of integers
is decidable by the minimal polynomial test.

When \(a_n\) enters the list its curve has no integral
points in the current field. In particular no ordinary
integral point can ever occur. Subsequently only a
request for this very label can add points to its curve.
At such a step there is a new point, and only finitely
many points can be added by Lemma~\ref{lem:list108}.
Every point over \(\mathcal O_L\) appears at a finite
step. These facts prove the two assertions on emptiness
and finiteness in the binary case.

In every arity the prescribed \(U=w^2\) lifts to a tuple
of ordinary integers by taking \(X_1=w^2\) if \(m=1\),
and \(\mathbf X=(w,0,\ldots,0)\) otherwise.
Moreover a fixed \(U\) admits only finitely many lifts
in \(\mathcal O_L^m\) when \(m\ge2\). Indeed each conjugate
of each \(X_j\) has absolute value at most the square root
of the largest absolute value of the conjugates of \(U\),
since all embeddings are real. This bounds the multiplicative
height by integrality, so the list can even be computed by
effective Northcott. Thus emptiness and finiteness transfer
in both directions.

We claim the more precise identity
\begin{equation}\label{eq:span108}
 V_{a_n,m}=\bigoplus_{\ell\ {\rm assigned\ to}\ n}
                       \F_2\cdot[D_\ell],
\end{equation}
where the summand is the line through the indicated
square class. The prescribed lifts realise each basis
vector. Conversely, suppose a tuple generates a quadratic
field \(H\). Its projection to \(C_{a_n}\) also generates
\(H\), since a rational integral projection is impossible.
Let \(\ell\) be the first stage containing the projection.
The label had already been assigned, and the stage was
for that label. By Lemma~\ref{lem:addfield108},
\(U\in H\cap K_{\ell-1}=\Q\), so \(U\in\Z\).
Consequently
\[
                 H=\Q\big(\sqrt{P(a_n+cU^2)}\big).
\]
The quadratic subfields of a finite multiquadratic layer
correspond to products of its generating classes by the
sign characters. If stage \(j\) belonged to another label,
then \(p_j\nmid P(a_n+cU^2)\), whether \(a_n\) had already
been assigned at that stage or was added later. This follows
respectively from Lemmas~\ref{lem:addfield108}
and~\ref{lem:addlabel108}. The valuation at \(p_j\)
therefore excludes the factor \([D_j]\).
This proves \eqref{eq:span108}. The disjointness of the
requests and the private prime valuations give all remaining
assertions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:fib108}, part (iii)]
Over \(\mathbb C\) the curve \(C_a\) is smooth, connected
and of genus three on completion, with two points removed at
infinity. In higher arity a singular point would require
\(2Y+H(T)=0\) and \(a+cU_m^2=-jc\). At such a point
\(U_m\ne0\), the relevant root of \(P\) is simple, and
some \(X_i\ne0\). Its derivative is therefore nonzero.
The generic fibre over \(C_a\) is a geometrically integral
quadric for \(m\ge2\), since \(U\ne0\) there and the
homogenisation has rank \(m+1\). Every fibre has dimension
\(m-1\), excluding vertical components. The degrees follow
by substitution.

Real points exist by positivity. At primes up to \(10000\)
the equation reduces to \(Y(Y+1)=0\) since \(c\) is
divisible by \(8\) and all the indicated primes and
\(a\equiv1\bmod c\). Lift \(Y=0\). For larger primes the
polynomial \(P(a+cw^4)\) has degree sixteen and at least
twelve simple geometric roots. At most one of the four
factors can have a multiple root, and they have disjoint
zero sets. By the quadratic character bound
\cite[Theorem~5.41]{LN}, at least
\((p-16-15\sqrt p)/2>0\) residues give a nonzero square.
Use the lift of \(U=w^2\) as before and apply Hensel's
lemma in \(Y\).

Finally every morphism \(\mathbb A^1\to C_a\) is constant.
It extends to a morphism of smooth projective completions,
so this follows from Riemann--Hurwitz. This already settles
\(m=1\). If the hypersurface for \(m\ge2\) were a product
\(V\times\mathbb A^1\) over \(\mathbb C\), its projection
to \(C_a\) would factor through the restriction to
\(V\times\{0\}\), by equality on all complex points.
Every scheme fibre would therefore be a product with
\(\mathbb A^1\). Yet over either point above \(U=0\)
the fibre \(\sum X_j^2=0\) has exactly one singular point.
A product with a line has either no singularities or a
positive-dimensional singular locus.
\end{proof}

\begin{example}\label{ex:fib108}
If a program prints \(7,7,11\) and stops, the two new
radicands \(D_1,D_2\) have valuation rows \((1,0)\) and
\((0,1)\) at their respective primes. Thus
\(\dim V_{a,m}=2\) and the quadratic point fields have
compositum of degree \(2^2=4\). There are at least two and
at most \(2^2-1=3\) such fields, according as the product
class occurs or not. Higher degree points do not enter
this calculation. All integral points together still form
a finite set.
\end{example}

\begin{corollary}\label{cor:arith108}
For every fixed \(m\ge1\), integral solubility of the family
over \(\mathcal O_L\) is many-one complete among computably
enumerable sets even on a computable slice where every
fibre is finite. On this slice there is at most one quadratic
point field. On another computable slice, infinitude of the
integral point set is \(\Pi^0_2\)-complete, and finiteness
is \(\Sigma^0_2\)-complete. All these hardness assertions
also hold if one counts only points generating a quadratic
field.
\end{corollary}
\begin{proof}
Use a program printing zero once on halting of a universal
simulation. For the second slice print \(r\) when the
program indexed by the input has halted on \(0,\ldots,r\).
Infinitely many distinct outputs are equivalent to totality,
a \(\Pi^0_2\)-complete predicate by search for a witness
to each computable existential test. In the infinite case
the basis points already give infinitely many quadratic
points. For the upper bounds, enumerate algebraic integers
using decidable membership, compute the fields generated
by finite tuples, and test the equation. Infinitude asks
for every \(k\) that some finite enumeration stage have
at least \(k\) distinct points. Complementation gives
the finiteness statement.
\end{proof}

\section{Exact counts of fields and quadratic points}
\subsection{Counting fields without taking their span}

Write \(\mathcal D_{a,m}(R)\) for the set of distinct
quadratic fields generated by the coordinates of individual
zeros in \(R^{m+1}\). For a finite number of outputs
\eqref{eq:span108} allows nontrivial products of basis
classes. We give two ways to exclude these products.

\newcommand{\exactfibclaim}{The construction of
Theorem~\ref{th:fib108} has the following refinements.
\begin{enumerate}
\item Given any total computable function
\(k\colon\mathbb N\to\mathbb N\), one can arrange that
\[
 \#\mathcal D_{a_n,m}(\mathcal O_L)=\#W_i(e)
 \qquad\text{whenever }\#W_i(e)\le k(n).
\]
All the conclusions of that theorem still hold on every input.
\item With \(a_n\equiv A\bmod c(n+1)!\) for a fixed positive
\(A\equiv1\bmod c\) in place of the congruence to one,
there is also one decidable ring \(R\) with
\(\Z\subset R\subset\mathcal O_L\), of fraction field \(L\),
such that
\[
          \#\mathcal D_{a_n,m}(R)=\#W_i(e)
\]
for every input, with no bound. The emptiness and finiteness
equivalences hold separately over \(R\) and \(\mathcal O_L\).
All coordinates range over the same ring in each assertion.
\end{enumerate}}
\begin{theorem}\label{th:exactfib108}
\exactfibclaim
\end{theorem}

\begin{proof}
For (i), when assigning \(a=a_n\), select
\(\max(k(n)-1,0)\) additional distinct primes
\(q_s>10000,\ q_s\equiv-1\bmod24\), for \(1\le s<k(n)\).
Choose them outside all earlier supports and moduli. Keep
them separate from all future reserve and extension primes.
Require \(a\equiv q_s\bmod q_s^2\) by the Chinese remainder
theorem. No condition on the splitting of these primes
in a later field is imposed.

Fix one such \(q=q_s\). The numbers \(2,3,c\) are
nonzero squares at \(q\), and \(-1\) is a nonsquare.
For every integer \(U\), the local square class of
\(P(a+cU^2)\) belongs to
\[
                     \{1,\epsilon,q\},
\]
where \(\epsilon\) is the nonsquare unit class. Indeed
if \(q\nmid U\) all four factors are units since
\(-1,-2,-3\) are nonsquares. If \(q\mid U\) the first
factor has order one with unit part one modulo \(q\),
and the remaining product reduces to \(6c^3\).
We can realise all three classes with \(U=w^2\).
Use \(w=0\bmod q\) for the last. For the other two,
the polynomial modulo \(q\) is
\[
            c^4w^4(w^4+1)(w^4+2)(w^4+3).
\]
The character estimate used above gives both signs
away from its roots. These prescriptions on \(w\) are
compatible with Lemma~\ref{lem:addfield108}.

Number the distinct outputs for this label in order of
processing, starting at one. At \(q_s\) prescribe the
classes \(1,q_s,\epsilon\) according as the number is
less than, equal to or greater than \(s\). If a product
of at least two classes from the first \(k(n)\) outputs
were a quadratic point field, take \(s\) equal to the
second largest index in its support. At \(q_s\) the
product has class \(q_s\epsilon\), impossible because
the projected \(U\) is an integer by the proof of
\eqref{eq:span108}. All single classes are realised,
proving (i). This argument uses just \(k(n)-1\) primes
when \(k(n)>0\).

For (ii) fix a prime \(l>10000\) congruent to \(-1\)
modulo \(24\). Choose \(A>0\) with
\(A\equiv1\bmod c,\ A\equiv l^2\bmod l^3\).
Impose \(a_n\equiv A\) modulo \(c(n+1)!\,l^3\).
In the construction use \(A\) in place of the auxiliary
label one, take all reserve and extension primes above
\(A+4c+l\), and require \(a_n\equiv A\) at all earlier
reserve and extension primes. Adjoin \(\sqrt{-1}\)
explicitly to the auxiliary field \(M\), so the Frobenius
condition still gives \(p\equiv3\bmod4\).
All these changes preserve the argument since the new
auxiliary numbers are negative and have zero valuation
at the reserve primes.

Require \(w\equiv0\bmod l\) at every step. Then
\(D_j=l^2d_j\) with \(d_j\) an integer unit at \(l\)
reducing to \(6c^3\), a nonzero square. Thus \(l\)
splits completely in every layer. Set
\[
 R=\Z+l\sum_{j\ge0}\Z\sqrt{d_j}+l^2\mathcal O_L ,
\]
with finite sums. This is a ring since the product of
two terms in the middle summand belongs to the last one.
It contains \(l^2\mathcal O_L\), so its fraction field
is \(L\). The prescribed point
\(Y=(l\sqrt{d_j}-H(T))/2\) belongs to \(R\), since
\(2Y\in R,\ Y\in\mathcal O_L\) and two is invertible
modulo \(l^2\). Its other coordinates are ordinary
integers. This preserves all the assertions about
emptiness and finiteness.

To decide membership first test integrality in \(L\)
and compute a finite layer containing the element.
Modulo \(l^2\) the ring of integers of this layer is
the algebra of functions on its sign group with values
in \(\Z/l^2\Z\), by complete splitting. The square roots
\(\sqrt{d_j}\) give unit multiples of the individual
sign characters. All products of the characters form a
basis by orthogonality since two is a unit. Passing to
a higher layer extends these functions by ignoring
the extra signs. Thus membership in \(R\) is exactly
the finite test that only the constant and the individual
signs occur, with the latter coefficients divisible by
\(l\). This also shows that \(R\) is proper.

Now consider a quadratic point over \(R\). Again \(U\)
is an integer, and \(v=2Y+H(T)\in R\) generates its
quadratic field. Its square is rational, so its conjugate
values differ by a single nontrivial character of the
sign group, possibly a product of several signs.
If \(l\nmid U\), all factors are units as in (i).
Then \(v\) is a unit times a nontrivial character
modulo \(l\), contradicting the constant reduction of
\(R\). If \(l\mid U\), we have
\[
       (a+cU^2)/l^2\equiv1+c(U/l)^2\ne0\bmod l .
\]
The other three factors are units, so \(v\) has
order exactly one. Its character must therefore be
an individual sign by the test modulo \(l^2\).
By \eqref{eq:span108} this sign belongs to the present
label, and each such sign is realised. This proves (ii).
\end{proof}

Neither assertion counts the individual points. For
example, the two conjugates of a quadratic point contribute
a single field. In (ii) the restriction to \(R\) concerns
only the unrestricted exact field count. The rank formula
still holds over the full ring of integers.

\subsection{One conjugate pair for each output}

The preceding argument counts fields. To count points of
degree two we must still control the number of integral
coordinates in each field. We change the quartic in the
projection so that a theorem of Cohn applies.

We use the coordinates and equation \eqref{eq:cohn108}
from the introduction.

\begin{theorem}\label{th:pairfib108}
\pairfibclaim
\end{theorem}

\begin{proof}
We specify all changes to the construction of
Theorem~\ref{th:fib108}. The binary base in \(U,Y\)
has genus three on completion since
\((a+c^2U^2)^4-1\) has eight simple roots. The two
points at infinity give exactly the same integral
finiteness argument as in Lemma~\ref{lem:except108}.
The list in Lemma~\ref{lem:list108} now uses the equation
\(v^2=T^4-1\). Adjoin \(i=\sqrt{-1}\) temporarily
and use the four factors \(T-\xi\), \(\xi^4=1\).
Their pairwise differences are units outside two.
For the first three roots write
\(u_j^2=T-\xi_j\), \(e_j=\xi_0-\xi_j\),
\(w'=u_0-u_2\) and \(r=(u_0-u_1)/w'\).
The same unit equation gives finitely many \(r\) and
\[
     (r^2-r)(w')^2=e_1-r e_2,\qquad
              2w'u_0=(w')^2-e_2.
\]
After testing the original field this lists all candidates.
The upper bound on real \(T\) again permits a new label
without old integral points.

Fix a prime \(l>10000,\ l\equiv7\bmod8\) and
\(A>1\) with \(A\equiv1+c\bmod c^2\) and
\(A\equiv1+l^2\bmod l^3\). Impose
\(a_n\equiv A\bmod c^2l^3(n+1)!\) and congruence to
\(A\) at old extension and reserve primes, taken above
\(A+l+10000\). Reserve \(r_a\) now by
\(a\equiv1+r_a\bmod r_a^2\), avoiding the earlier
radicands and all earlier \(b\pm1\).
For a request at \(a\), take the auxiliary field generated
over \(E\) by \(i\) and the square roots of \(\pm1-b\)
for \(b=A\) and the other labels. Complex conjugation
negates all these radicals. The reserve prime shows
that \(\sqrt{1-a}\) gives a further quadratic extension,
so we can again prescribe that it be fixed. The resulting
prime \(p\equiv3\bmod4\) splits completely in \(E\).
The only fourth roots of unity in \(\F_p\) are \(1,-1\).
Consequently \(T^4-1\) is a unit above \(p\) for every
old integral \(U\) on all other labels. On the requested
label \((1-a)/c^2\) is a nonzero fourth power modulo \(p\).

For each candidate require
\[
 w=lq,\quad q\ne l\ \text{prime},\quad q\equiv3\bmod4,
 \quad w\equiv1\bmod3,\quad
 T_w=a+c^2w^4,\quad D=T_w^4-1 .
\]
Prescribe \(w\) at \(p^2\) to make \(v_p(T_w-1)=1\).
At the earlier extension primes and every reserve prime
choose nonzero residues avoiding the at most sixteen
roots of \(D\). The resulting conditions on \(q\)
form a reduced progression by the Chinese remainder
theorem. At \(l\) we have \(v_l(D)=2\) and
\(D/l^2\equiv4\bmod l\).

We can further require that the squarefree part \(d\)
of \(D\) satisfy
\begin{equation}\label{eq:size108}
                         d>4w^2.
\end{equation}
Here and below the squarefree part of a positive integer
is the product of the primes of odd order. To see this,
hold the progression fixed and consider \(X/2<w\le X\).
Each of \(T_w-1,T_w+1,T_w^2+1\) has squarefree part
greater than \(X^{4/5}\) except for
\(O_a(X^{4/5}\log X)\) integers \(w\) in total, with
\(c\) fixed. Indeed a given squarefree part \(f\) leads
respectively to
\[
             x^2-fy^2=1-a,\quad -1-a,\quad -1
\]
with \(x=cw^2,cw^2,T_w\), respectively. For each fixed
nonzero right hand side \(N\) there are \(O_{N,c,a}(\log X)\)
positive solutions of these sizes, uniformly in \(f\).
For \(f=1\) factor the difference of squares. For \(f>1\)
the ideal generated by \(x+y\sqrt f\) divides \((N)\),
so there are boundedly many possibilities independently
of the quadratic field. For a fixed ideal, ratios are
totally positive units of norm one, and any ratio greater
than one is at least \((3+\sqrt5)/2\) by its integral
trace. The positive values \(x+y\sqrt f\) are between
one and \(O_{a,c}(X^4)\), proving the bound.

The three factors overlap only at two. Their product
therefore has squarefree part at least \(X^{12/5}/4\)
outside the exceptional set. The prime number theorem
in the fixed reduced progression \cite{MV72} supplies
\(\gg X/\log X\) choices for \(w=lq\), with a constant
depending on the progression. Thus \eqref{eq:size108}
can be imposed by a terminating search. As before, when
rejecting an extension for an unwanted integral \(U\),
start again with a new \(p\). The progression need only
be fixed during the search for that candidate.

The chosen coordinate \(U=w^2\) lifts to ordinary integers
in every arity, by taking \(X_1=(w^2-1)/3\) for \(m=1\)
and \(X_m=(w-1)/3\) with the others zero for \(m\ge2\).
Both roots \(Y\) are integral by monicity. The proof of
\eqref{eq:span108} and the finiteness argument carry over:
at the step where a quadratic projection first appears,
\(U\) is rational and integral. For any fixed \(U\),
total reality bounds every conjugate of every \(X_i\)
by the displayed formulas, so there are only finitely
many integral lifts. In the ring \(R\) of the proof of
Theorem~\ref{th:exactfib108}(ii), now defined with
\(d_j=D_j/l^2\), the prescribed \(Y\)'s belong to \(R\)
because \(2s\) is invertible modulo \(l^2\).
If \(l\nmid U\), then \(T^4-1\) is a unit at \(l\):
\(T\equiv1+c^2U^2\) cannot be \(1\), and to exclude
\(-1\) we use \(l\equiv7\bmod8\),
so \(-2\) is a nonsquare. If \(l\mid U\), then
\((T-1)/l^2\equiv1+c^2(U/l)^2\ne0\bmod l\).
Thus the same character test on \(2sY+B\) shows that
every quadratic point over \(R\) generates an individual
assigned field.

Fix one such field \(\Q(\sqrt d)\). For its points the
positive integer \(T\) satisfies
\[
                       T^4-d y^2=1
\]
with \(y\) a positive integer, since \(T^4-1\) has
squarefree part \(d\). Cohn's theorem
\cite{Cohn108,BW108} gives at most one positive solution
for squarefree \(d\ne1785\). Our \(d\) is divisible
by the private prime \(p>10000\). Hence \(T=T_w\)
and \(U=\pm w^2\). In the binary case \(U\equiv1\bmod3\)
selects the positive sign and determines \(X_1\).

For \(m\ge2\) positivity gives \(U=w^2\).
Each conjugate of every coordinate \(X_i\) has absolute
value at most \(w\). Any nonrational algebraic integer
in \(\Q(\sqrt d)\) differs from its conjugate by at least
\(\sqrt d>2w\), so all these coordinates are integers.
In a representation of \(w^2\) as two ordinary squares
both coordinates are multiples of \(l\) and \(q\),
as each prime is three modulo four. Thus one coordinate
is zero and the other is \(\pm w\). Since
\(3X_m+1\equiv1\bmod3\), it equals \(w\), and the
remaining coordinates vanish. Precisely the two conjugate
values of \(Y\) remain.

Finally \(U\) has no critical value other than possibly
zero, which is not a branch value on the base. This proves
smoothness. In arity at least three, over an algebraic
closure of the function field of the base, the polynomial
\(U-(\sum_{i<m}X_i^2)^2\) in the first \(m-1\)
coordinates is not a square, as is seen by setting
all but one variable to zero. This proves geometric
integrality of the generic fibre, with the same argument
using \(U-X_1^2\) for \(m=2\). All fibres have the
expected dimension. Degrees follow directly from
\eqref{eq:cohn108}. The reduction at small primes is
\(Y(Y+1)\). At \(p>10000\) the polynomial
\((a+c^2w^4)^4-1\) has at least twelve simple geometric
roots, giving a nonzero square value by the same character
bound as before. Since three is invertible, \(U=w^2\)
lifts to the desired coordinates modulo \(p\). Hensel's
lemma in \(Y\) applies, and positivity gives real points.

The argument against a line factor in
Theorem~\ref{th:fib108} applies directly for \(m=1,2\).
For \(m\ge3\) use a fibre at \(U=0\). The reduced singular locus
of this fibre is \(3X_m+1=\sum_{i<m}X_i^2=0\).
It has a unique singular point. Taking the reduced singular
locus commutes with forming a product with a smooth line,
so this too excludes a line factor.
\end{proof}

\begin{corollary}\label{cor:boundedpair108}
For any total computable bound \(k(n)\) the construction
of Theorem~\ref{th:pairfib108} can be chosen so that
the exact conjugate-pair count holds also over
\(\mathcal O_L\) whenever \(\#W_i(e)\le k(n)\).
In particular one obtains a computable reduction of the
halting problem to integral solubility over a fixed
\(\mathcal O_L\), in each of the stated degrees, in which
every point set is finite and has either zero or exactly
two points of degree two.
\end{corollary}
\begin{proof}
Combine the two constructions. For each label take the
extra primes \(q_s\) of Theorem~\ref{th:exactfib108}(i)
now congruent to seven modulo eight, distinct from \(l\).
Require \(a\equiv1+q_s\bmod q_s^2\).
If \(q_s\mid U\), then \(T^4-1\equiv4q_s\bmod q_s^2\).
Otherwise \(T\equiv1+c^2U^2\) cannot be \(1\) or \(-1\)
modulo \(q_s\), and there are no further fourth roots
of unity. This gives the same three local classes.
For \(U=w^2\) both unit signs occur by the degree-sixteen
character estimate, since only the root zero is multiple.

For output number \(j\), put \(w=lq_j q\) if \(j<k(n)\),
and \(w=lq\) otherwise. The varying prime \(q\) avoids
all these fixed primes and still runs in a reduced
progression. Indeed at \(q_j\) the ramified class is
automatic, and all prescribed residues at the other
primes are units. The size estimate applies unchanged
to this fixed multiple of a prime. Now \(w\) is
squarefree with every prime three modulo four, so the
two-square argument also applies. The second largest
index in any product of at least two classes excludes
it exactly as before. For the last assertion take
\(k(n)=1\) and a program printing once on halting.
\end{proof}

\begin{example}
Suppose the program prints \(7,7,11\) and stops,
and take \(k(n)=2\). The only extra prime needed
has local classes \(q_1,\epsilon\) for the first
and second outputs. Their product \(q_1\epsilon\)
is forbidden. Thus the counts of fields and of
degree-two points over the full ring are respectively
\(2\) and \(2\cdot2=4\) in every arity. In the
ternary case the first pair has \(X_1=0\),
\(X_2=(lq_1q-1)/3\), giving
\(U=(lq_1q)^2\) and the two values
\((-B\pm\sqrt{T^4-1})/(2s)\). The repeated output
contributes nothing. No conclusion about the exact
number of higher-degree points is needed.
\end{example}
\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}